%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{The sharp asymptotic constant in Rump's convolution problem}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}

%% file: abstract.tex
We determine the leading constant for the smallest Euclidean norm of a full convolution of two unit vectors of equal length, over both the reals and the complex numbers. More generally we obtain a sharp asymptotic equivalent for the product of two circle norms relative to the norm of the product. Controlling both ends of the coefficient sequence at once gives an entropy correction that the equally spaced root construction misses. Reflected real polynomials attain the equivalent.

%% file: manuscript.tex
\section{What equally spaced roots miss}
Multiplying two polynomials convolves their coefficient lists.
Even when each list has norm one the product can be exponentially
small. The exponential rate alone cannot tell whether a proposed
minimizer is even within a fixed factor of the optimum.

\input{sections/claim}

Boyd~\cite{boyd} found the exponential base for the maximum norm.
Rump and Sekigawa~\cite{rs} analyzed factors formed from two semicircles
of roots. In Rump's global optimization problem~\cite{rump} one needs
the Euclidean norm of the actual optimum. We bound the two factors at
two angles by the logarithm of their product along a diameter. Only
near opposite angles can compete. There, the beginning and the end of
the product's coefficient list both enter. Charging each end separately
loses the constant. We project them together and then construct
polynomials attaining the resulting bound.
The theorem concerns the limit and does not classify every finite optimizer.

\input{sections/proof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments, compared prior work and drafted the text. A separate AI
reader examined the central argument. There has been no external
peer review or formal verification. Human mathematical review is pending.

%% file: sections/claim.tex
\begin{statementblock}{Theorem}{euclidean}{The smallest convolution}

For real or complex unit vectors of length \(N+1\), the smallest Euclidean norm of their full convolution is asymptotic to

\[  2\sqrt{2N}\exp(-4GN/\pi-E/2).\]

Here \(G\) is Catalan\textquotesingle s constant and \(E\) is the explicit entropy integral below. The same leading constant is attainable when the second vector is obtained by alternating the signs of the first.

\end{statementblock}

%% file: sections/proof.tex
\section{A law for two factors}\label{sec:1}

Use probability arc measure \(d\sigma=dt/(2\pi)\) on the unit circle. Write \(\|P\|_p\) for the circle \(L^p\) size of a polynomial, including the maximum when \(p=\infty\). Let

\[\begin{aligned}
 G&=\int_0^1\frac{\arctan t}{t}\,dt,\quad \beta=e^{2G/\pi},\\
 w(t)&=\frac{2}{\pi}\frac{\operatorname{arctanh}(\cos t)}{\cos t},
 &E&=\int w\log w\,d\sigma,\quad C_r=\|1+z\|_r .
\end{aligned}\]

Use continuity where \(\cos t=0\). The singularities at \(0,\pi\) are logarithmic. We will see that \(\int w\,d\sigma=1\).

\begin{statementblock}{Theorem}{circle}{Two polynomial factors}

For fixed \(0<p\le\infty\), \(1\le r\le\infty\), and nonzero polynomials over either the reals or the complex numbers,

\[ \sup_{\deg P+\deg Q\le M}
       \frac{\|P\|_p\|Q\|_p}{\|PQ\|_r}
 \ \sim\ \frac{e^{E/r}}{C_r}\,\beta^M (pM)^{-1/p}
                  \qquad(M\to\infty).                         \tag{1}\]

At infinity set \((pM)^{-1/p}=1\) or \(e^{E/r}=1\), respectively. For even \(M\) the same equivalent holds with both degrees required to equal \(M/2\) and with \(Q(z)=P(-z)\) up to sign. The examples then have all roots on the unit circle in opposite open half-planes, and one factor can have all its coefficients positive.

\end{statementblock}

By Parseval, taking \(p=r=2\) and \(M=2N\) proves

\[      \min_{\|a\|_2=\|b\|_2=1}\|a*b\|_2
           \ \sim\ 2\sqrt{2N}\,\beta^{-2N}e^{-E/2},             \tag{2}\]

where the vectors have length \(N+1\) and the convolution has length \(2N+1\). This is the unsquared convention of \href{https://www.tuhh.de/ti3/paper/rump/RuSe06.pdf\#page=4}{Rump and Sekigawa, equations (2.8) to (2.11)}. For the squared objective in \href{https://www.tuhh.de/ti3/paper/rump/Ru09a.pdf\#page=1}{Rump\textquotesingle s model problem, equations (3) and (4)}, square the right side.

\href{https://doi.org/10.1112/blms/26.5.449}{Boyd} already gives the sharp exponential base for suprema on the unit circle. \href{https://www.tuhh.de/ti3/paper/rump/RuSe06.pdf\#page=6}{Rump and Sekigawa, Theorem 2.9 and Proposition 2.12} bound the Euclidean problem and analyze a particular pair of factors. The question in (2) concerns the leading constant for the \emph{optimum}. In the proof their equally spaced root construction corresponds to a constant end polynomial. An optimized nonconstant end polynomial changes the asymptotic ratio by \(e^{E/2}>1\). This does not prove their \href{https://www.tuhh.de/ti3/paper/rump/RuSe06.pdf\#page=8}{finite optimizer conjecture, Section 3}, or settle the precise ratio of structured and unstructured matrix condition numbers.

\subsection{A bound at two angles}\label{a-bound-at-two-angles}

Normalize \(H=PQ\) by \(\|H\|_r=1\). Write the two evaluation points as \(e^{i(\alpha+s)},e^{i(\alpha-s)}\) with \(0<s<\pi\). Apply the upper half-plane Poisson inequality to the logarithm of the modulus of

\[              P(e^{i\alpha}z)\widetilde Q(e^{-i\alpha}z)\]

at \(z=e^{is}\), where a tilde conjugates coefficients. On the real line the modulus is \(|H(e^{i\alpha}x)|\). For a polynomial the inequality follows factor by factor. Reflecting any upper half-plane root across the real line preserves boundary modulus and increases the interior modulus. The logarithm for a root in the closed lower half-plane equals its Poisson extension, by the disk mean-value formula after a linear fractional change of variable. Boundary logarithmic singularities follow by a limit. Thus equality holds when there are no upper half-plane roots.

Put

\[  k_s(x)=\frac{\sin s}{\pi(x^2-2x\cos s+1)},\quad
  A(z)=H(e^{i\alpha}z),\quad B(z)=z^M A(1/z).\]

Inverting the part of the integral with \(|x|>1\) gives

\[ \log |P(e^{i(\alpha+s)})Q(e^{i(\alpha-s)})|
 \ \le\ M J(s)+\int_{-1}^1 k_s(x)\log|A(x)B(x)|\,dx,            \tag{3}\]

where \(J(s)=\int_{\mathbb R} k_s(x)\log^+|x|\,dx\). The maximum of \(J\) is unique at \(\pi/2\), and

\[             J(\pi/2)=\log\beta,\quad J''(\pi/2)=-1/\pi .\]

Indeed integrating the probability of \(|x|>a\) over \(a>1\) gives

\[                 J(s)=\frac1\pi\int_1^\infty
                 \arctan\frac{2a\sin s}{a^2-1}\,\frac{da}{a}.\]

At \(\pi/2\) the arctangent is \(2\arctan(1/a)\). Differentiating twice there gives the integral of \(-2(a^2-1)/(\pi(a^2+1)^2)\). This representation also gives continuity down to the endpoints with value zero.

\subsection{The two ends share one norm budget}\label{the-two-ends-share-one-norm-budget}

We claim that uniformly along \(s\to\pi/2\), \(M\to\infty\), the integral in (3) has upper limit at most

\[                        E/r-\log C_r.                          \tag{4}\]

Using independent unit bounds on \(A\) and \(B\) would lose a factor \(C_r\). Although they come from the same polynomial, their low-degree parts can differ.

For fixed \(0<b<1\), the following estimate retains both parts. Here \(z,\eta\) are independent uniform points of the unit circle.

\[           \| A(bz)+\eta B(b/z)\|_{L^r(z,\eta)}\le1+o(1)
                   \quad(M\to\infty).                          \tag{5}\]

To see this, convolve \(A(\zeta)\) on the circle with the nonnegative kernel

\[                F_K(z/\zeta) F_L(\eta/\zeta^M),\]

where \(F_j\) is the Fejer kernel with Fourier coefficients \((1-|k|/(j+1))_+\). For \(K<M\) this kernel integrates to one in \(\zeta\) and also in \((z,\eta)\). Hence the map contracts \(L^r\) by Jensen\textquotesingle s inequality or the supremum bound. Since the frequencies of \(A\) lie in \([0,M]\), the output keeps only the Fejer sums of the first \(K+1\) coefficients of \(A\) and of \(B\), the second in negative powers of \(z\) and multiplied by \(\eta L/(L+1)\). Let \(L\) tend to infinity. Apply ordinary Poisson smoothing in \(z\) at radius \(b\), another contraction. Take \(K=M-1\). Since every coefficient has modulus at most one, the uniform approximation error in (5) is bounded by twice

\[                \sum_{j=0}^{M-1}(j/M)b^j+b^M.\]

This proves (5) without assuming convergence of either coefficient sequence.

For complex scalars \(a,c\) one has

\[                 \|a+\eta c\|_{L^r(\eta)}\ge C_r\sqrt{|ac|}.\]

After phase changes the squared integrand has constant term \(|a|^2+|c|^2\ge2|ac|\) and cosine term \(2|ac|\cos t\). Consequently for \(D_b(t)=\sqrt{|A(be^{it}) B(be^{-it})|}\),

\[                          \|D_b\|_r\le(1+o(1))/C_r.             \tag{6}\]

Now \(k_s\) converges uniformly on \([-1,1]\) to \(1/(\pi(1+x^2))\). We use it only for an upper bound on logarithms, possibly very negative. More precisely \(k_s\ge(1-o(1))k_{\pi/2}\) with a uniformly small nonnegative remainder. The positive logarithms are bounded by \(2\log(1/(1-|x|))\) in sum, by the coefficient bound. This controls the remainder and permits discarding the tails \(b<|x|<1\) at a cost tending to zero as \(b\uparrow1\).

On \([-b,b]\) apply the disk Poisson inequality at radius \(b\) to the two logarithms separately. By reflection symmetry the resulting upper bound is

\[      \int w_b(t)\log D_b(t)\,d\sigma,\qquad
      w_b(t)=\int_{-1}^1 \frac{2b}{\pi(1+b^2 y^2)}
                \frac{1-y^2}{1-2y\cos t+y^2}\,dy .\]

At \(b=1\) substitute \(u=2y/(1+y^2)\) to obtain \(w\) as stated. The mass \(a_b=\int w_b\,d\sigma\) tends to one and the densities increase to \(w\), so their entropy integrals converge by the logarithmic endpoint bound. Jensen\textquotesingle s inequality with density \(v_b=w_b/a_b\) yields

\[        \int w_b\log D_b\,d\sigma
           \le a_b\left(\log\|D_b\|_r+
                        r^{-1}\int v_b\log v_b\,d\sigma\right).\]

For \(r=\infty\) use the supremum directly. First let \(M\) tend to infinity in (6), then \(b\uparrow1\). This proves (4).

\subsection{From two angles to two norms}\label{from-two-angles-to-two-norms}

Write \(K_r=e^{E/r}/C_r\). Equations (3) and (4) give

\[ |P(e^{i(\alpha+s)})Q(e^{i(\alpha-s)})|
       \le (K_r+o(1))\,e^{MJ(s)}
               \qquad\big(|s-\pi/2|\le M^{-1/3}\big).          \tag{7}\]

Outside that range the product is at most \(\beta^M e^{-cM^{1/3}}\) for some \(c>0\) and all sufficiently large \(M\), since \(|A|,|B|\le M+1\) on the closed disk. This already gives the upper bound at \(p=\infty\).

For finite \(p\) consider only sequences with norm product at least a fixed positive multiple of \(\beta^M M^{-1/p}\), since others cannot contradict the bound. Choose an angle of maximum for each factor. Their separation is within \(2M^{-1/3}\) of \(\pi\) by the preceding estimates. Outside an arc of radius \(5M^{-1/3}\) about its maximum each factor is exponentially small relative to that maximum, by testing it against the other maximum. Those arcs capture \(1-o(1)\) of each \(p\)th power integral. Indeed on an interval of length at least a constant times \(1/M\) an individual polynomial stays above half its maximum by Bernstein\textquotesingle s inequality.

Write the two angles locally as \(\theta_0+u\) and \(\theta_0-\pi-v\), where \(\theta_0\) is the first maximum. Their half-separation is \(\pi/2+(u+v)/2\). The estimate (7) holds also with any fixed multiple of \(M^{-1/3}\) as the cutoff. Taylor expansion on these arcs gives

\[ |P(e^{i(\theta_0+u)})Q(e^{i(\theta_0-\pi-v)})|
 \le (K_r+o(1))\beta^M
        \exp\!\left[-\frac{M}{2\pi}\left(\frac{u+v}{2}\right)^2\right].\]

Here the fourth-order remainder times \(M\) tends to zero by symmetry of \(J\).

Apply the midpoint Prekopa-Leindler inequality on the line to the \(p\)th powers on the two arcs, extended by zero. In detail, if \(\sqrt{f(u)g(v)}\le h((u+v)/2)\) then \(\sqrt{\int f\int g}\le\int h\). For our functions this follows by normalizing both integrals to one and transporting \(f\) increasingly to \(g\) by the quantile map \(T\). Change variables to \((u+T(u))/2\) and use \((1+T')/2\ge\sqrt{T'}\) and \(g(T)T'=f\). Interior zeros form a finite set and the substitution can be made on the intervening intervals.

Here the integral of the Gaussian raised to \(p/2\), divided by \(2\pi\), is \(1/\sqrt{pM}\). Raising the resulting bound to \(2/p\) proves the upper half of (1).

\subsection{Matching real factors}\label{matching-real-factors}

Fix a real even polynomial \(f\) with no zero in the closed disk, positive at zero. Write \(g(z)=f(iz)\) and choose \(M>2\deg f\). Set

\[         H_M(z)=g(z)+\lambda z^M g(1/z),\qquad
         \lambda=(-1)^{\lfloor M/2\rfloor}.\]

All roots are on the unit circle. Indeed the second term divided by the first is analytic in the disk, has modulus one on the boundary and vanishes at zero, so there is no root in the open disk. Reciprocity finishes the argument. At \(\pm i\) the two terms either agree or differ in phase by a right angle, so neither point is a root. Split the roots into the open left and right half-planes to give real factors \(P,Q\), with \(P\) on the left. For even \(M\) the polynomial is even and the two factors are reflections up to scale. Choose their scales equal in modulus. Conjugate pairs in the left half-plane give quadratics with positive coefficients and any real root there is \(-1\).

On the unit circle the two terms of \(H_M\) have the same modulus. Thus

\[                         \|H_M\|_r\to C_r\|f\|_r .              \tag{8}\]

For finite \(r\) integrate the continuous function of the two angles \((z,\eta)\mapsto |g(z)+\lambda\eta g(1/z)|^r\) along \(\eta=z^M\). Trigonometric polynomial approximation gives the product integral in the limit for each of the two signs. For \(r=\infty\) one can approach any desired pair of angles with such points.

Take \(\alpha=-\pi/2\) in (3). The roots of \(P(-iz)\widetilde Q(iz)\) lie in the lower half-plane, so we have equality before normalization. On \([-1,1]\),

\[ H_M(-ix)=f(x)+\lambda(-i)^M x^M f(1/x).\]

The second term vanishes in the limit on the open interval. The logarithmic modulus is uniformly bounded there for large \(M\). Near the endpoints \(f(1/x)>0\) and the second term has nonnegative real part since \(x^M\) is nonnegative for even \(M\) and the multiplier is imaginary for odd \(M\). Away from the endpoints convergence is uniform. The reversed polynomial has the same modulus on this diameter by reciprocity and real coefficients. Consequently for \(s\to\pi/2\) the residual integral in (3) converges to

\[             \int_{-1}^1\frac{2\log|f(x)|}{\pi(1+x^2)}\,dx
                    =\int w\log|f|\,d\sigma ,\]

where the disk Poisson formula is exact because \(f\) has no zeros.

The left side of (7) is now known asymptotically along a whole line of angle pairs. Integrate its \(p/2\) power over \(|s-\pi/2|\le M^{-1/3}\). By Cauchy-Schwarz this integral with measure \(ds/(2\pi)\) is at most \((\|P\|_p\|Q\|_p)^{p/2}\). The same Gaussian integral as above, or just the center at \(p=\infty\), and (8) give the desired lower bound with \(K_r\) replaced by

\[                 \frac{\exp(\int w\log|f|\,d\sigma)}
                           {C_r\|f\|_r}.\]

These constants approach \(K_r\). For \(r=\infty\) take \(f=1\). Otherwise truncate \(w\) from above by a large number. Approximate \(1/r\) times the logarithm of the truncated density uniformly by a real trigonometric polynomial with only even cosine modes. Replace \(\cos(2jt)\) by \(z^{2j}\) and exponentiate. The resulting even analytic function is zero-free and its boundary log modulus is the trigonometric polynomial. Taylor truncation gives an admissible \(f\) by uniform approximation on the closed disk. Let the approximation errors tend to zero and then remove the truncation, using integrability of \(w\log w\). This proves (1).

\subsection{What the end polynomial changes}\label{what-the-end-polynomial-changes}

For the equal-length Euclidean problem the construction with \(f=1\) has limiting ratio to the optimum \(e^{E/2}\) in the \textbf{minimization} convention. Indeed the upper bound on its factor norm product from the same midpoint argument uses exactly the residual constant \(1/C_2\) near the maximizing angles. For clarity, the normalized product is \((1+\lambda z^M)/\sqrt2\) there. In every orientation the logarithm of the absolute value of either end polynomial on \(|x|<1\) is at most \(-\log\sqrt2+\log(1+|x|^M)\). The latter term contributes \(o(1)\) near \(s=\pi/2\). This proves the asserted ratio. It is strictly greater than one by strict convexity, since \(w\) is a nonconstant probability density.

The distinction between the exponential rate and the equivalent matters here. The balanced consecutive half-circles of roots already give the rate. Optimizing the two ends of their product changes the leading factor even though the degrees, the side of each root and the limiting root distribution can all be kept the same.